\documentclass[11pt]{amsart}
\usepackage{lmodern}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={The Rogers-Shephard inequality for asymmetric Lp-zonoids and projections of lq-balls},
  pdfauthor={Yoshitsugu Kojima}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Sph}{\mathbb S^{n-1}}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\inte}{int}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\begin{document}

\title[Rogers--Shephard inequality for asymmetric $L_p$-zonoids]{The Rogers--Shephard inequality for asymmetric $L_p$-zonoids and projections of $\ell_q$-balls}
\author{Yoshitsugu Kojima}
\thanks{ORCID: \href{https://orcid.org/0009-0001-7629-4055}{0009-0001-7629-4055}.
The proofs and the text were generated primarily by AI systems; see Section~\ref{sec:production}.}
\date{3 January 2027}

\begin{abstract}
Let $1\le p\le\infty$ and $1/p+1/q=1$. We prove that $|Z\oplus_p(-Z)|\le2^n|Z|$ for every asymmetric
$L_p$-zonoid $Z$ in $\mathbb R^n$, where $\oplus_p$ is the Firey sum, and we determine the equality cases.
Equivalently, the projection of the unit ball of $\ell_q^m$ onto an $n$-dimensional subspace has at most
$2^n$ times the volume of the projection of its part in the positive orthant. This confirms two
conjectures of Fradelizi, Manui, Meyer and Ndiaye, who proved the case $p=2$, except that the proposed
equality condition for projections has to be changed when $q=1$. For zonotopes and $1<p<\infty$, both volumes are, up to the
same constant factor, expected volumes of random polytopes: the convex hull $P$ of the origin and independent random
multiples of the generating vectors, and the convex hull of $P\cup(-P)$. The inequality then follows from the classical
Rogers--Shephard inequality applied to each sample of $P$, and the general case follows by approximation.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Volume in the relevant $n$-dimensional space is denoted by $|\cdot|$, and $h_K(u)=\max_{x\in K}\ip ux$ is the support function
of a compact convex set $K$. For compact convex sets $K,L\subset\R^n$ containing the origin and $1\le p<\infty$, the
\emph{Firey sum} $K\oplus_pL$ is defined by $h_{K\oplus_pL}^p=h_K^p+h_L^p$, and
$K\oplus_\infty L=\conv(K\cup L)$. An \emph{asymmetric $L_p$-zonotope} is a Firey sum of finitely many segments
containing the origin, and an \emph{asymmetric $L_p$-zonoid} is a Hausdorff limit of asymmetric $L_p$-zonotopes.
Asymmetric $L_p$-zonotopes were introduced by Weberndorfer \cite{Weberndorfer}. Throughout, $1/p+1/q=1$, $B_q^m$ is the unit ball of
$\ell_q^m$, and $B_{q,+}^m=B_q^m\cap[0,\infty)^m$.

If $C$ is a compact convex set with $0\in C$, the Rogers--Shephard inequality \cite{RS58}, see \cite[(2)]{FMMN}, states that
\begin{equation}\label{eq:RS}
 |\conv(C\cup(-C))|\le2^n|C|,
\end{equation}
and if $C$ has interior points, equality holds if and only if $C$ is a simplex with a vertex at the origin. We prove the
following analogue.

\begin{theorem}\label{thm:zonoid}
Let $1\le p\le\infty$ and let $Z\subset\R^n$ be an asymmetric $L_p$-zonoid. Then
\begin{equation}\label{eq:main1}
 |Z\oplus_p(-Z)|\le2^n|Z| .
\end{equation}
For $p=1$ equality always holds. For $1<p\le\infty$ equality holds if and only if $Z$ is contained in a hyperplane or
$Z=TB_{q,+}^n$ for an invertible linear map $T$.
\end{theorem}

For a subspace $E$ of $\R^m$ let $P_E$ be the orthogonal projection onto $E$.

\begin{theorem}\label{thm:proj}
Let $m\ge n\ge1$, let $E$ be an $n$-dimensional subspace of $\R^m$, and let $1\le q\le\infty$. Then
\begin{equation}\label{eq:main2}
 |P_EB_q^m|\le2^n|P_EB_{q,+}^m| .
\end{equation}
\begin{itemize}
\item[(a)] For $1<q<\infty$ equality holds if and only if $E$ is spanned by $n$ unit vectors with nonnegative coordinates
and pairwise disjoint supports.
\item[(b)] For $q=1$ equality holds if and only if $\conv(0,P_Ee_1,\dots,P_Ee_m)$ is an $n$-dimensional simplex with a
vertex at the origin.
\item[(c)] For $q=\infty$ equality always holds.
\end{itemize}
\end{theorem}

The constant $2^n$ is optimal, since equality holds for $m=n$.

\begin{corollary}\label{cor:intrinsic}
Let $V_n$ denote the $n$th intrinsic volume. For $m\ge n\ge1$ and $1\le q\le\infty$ we have
$V_n(B_q^m)\le2^nV_n(B_{q,+}^m)$. If $m>n$ and $1<q<\infty$, the inequality is strict.
\end{corollary}

\begin{proof}
By Kubota's formula, $V_n(K)$ is a constant depending on $m,n$ times the average of $|P_EK|$ over all
$n$-dimensional subspaces $E$. So the inequality follows from \eqref{eq:main2}. Let $m>n$ and $1<q<\infty$. If $n\ge2$,
the vectors $P_Ee_i$ are nonzero and pairwise nonparallel for almost every $E$, whereas in the case of equality in
\eqref{eq:main2} the nonzero ones lie on only $n<m$ lines. If $n=1$, there is strict inequality for every line spanned by a vector with a positive and a negative
coordinate.
\end{proof}

\subsection*{Relation to earlier work}
Inequality \eqref{eq:main1}, with the equality condition stated for $p>1$, is Conjecture~1 of Fradelizi, Manui, Meyer and Ndiaye
\cite{FMMN}, and \eqref{eq:main2} is their Conjecture~2. They showed that the two inequalities are equivalent, noted that the cases $p=1$ and $p=\infty$ of
\eqref{eq:main1} are elementary and classical, respectively, and proved both conjectures for $p=2$, using the reverse Brascamp--Lieb inequality. They
also proved \eqref{eq:main2} for all $q$ when $n=1$ or $n=m-1$, and the inequality of Corollary~\ref{cor:intrinsic} for $q\ge2$. They also remarked
that it is not clear whether the equality condition extends from zonotopes to zonoids; Section~\ref{sec:limit}
deals with this point. They formulated the condition in (a) in terms of a partition of $\{1,\dots,m\}$ and
conjectured it for all $q\ge1$. For $q=1$ it is sufficient but not necessary, see Example~\ref{ex:q1}; for $q=\infty$ equality always holds, as they note.

Their Conjecture~3 replaces $B_q^m$ in \eqref{eq:main2} by an arbitrary unconditional convex body. A counterexample, checked in
Lean according to its authors, has been reported in \cite{Omega}. If this is correct, a proof of \eqref{eq:main2} has to use more than the unconditionality of $B_q^m$. The special property used here is Proposition~\ref{prop:identity}.
Their Conjectures~4 and~5 concern bodies with a centre of symmetry and are not considered here; for these see \cite{KM,Kitamura}.

For arbitrary convex bodies $K$ containing the origin, a sharp upper bound for $|K\oplus_p(-K)|/|K|$ was proved by Kotrbat\'y and Mouamine \cite{KM}, and
Gardner \cite{Gardner} extended it, with the equality condition, to more general additions. For $n\ge2$ and $1\le p<\infty$ the constant in that bound is larger than $2^n$, so
it does not imply \eqref{eq:main1}, in which $Z$ is an asymmetric $L_p$-zonoid with the same exponent $p$ as the sum.

Two-sided estimates for the volume of Firey sums of symmetric segments in terms of determinants were studied by Gordon and Junge \cite{GJ}. Convex
sets associated with max-stable distributions, whose marginals are Fr\'echet distributed like the random radii below, were
studied by Molchanov \cite{Molchanov}. Convex hulls of Poisson processes with a power-law
intensity, which are related to the limits of our random polytopes, were studied by Kabluchko, Marynych, Temesvari and
Th\"ale \cite{KMTT}, who computed expected intrinsic volumes in the rotation-invariant case. We do not use these results. We have not found
Proposition~\ref{prop:identity} in the literature, but we cannot exclude that it is known in a different form.

\section{Two expected volumes}\label{sec:identity}

In this section $1<p<\infty$. Let $a_1,\dots,a_m\in\R^n$, and let $A$ be the linear map $\R^m\to\R^n$ with $Ae_i=a_i$. Let $R_1,\dots,R_m$ be independent
positive random variables with
\[
 \PP(R_i>r)=e^{-r^p}\qquad(r\ge0),
\]
and put
\[
 P=\conv(0,a_1/R_1,\dots,a_m/R_m),\qquad P^\pm=\conv(P\cup(-P)).
\]

\begin{proposition}\label{prop:identity}
With $c_{n,p}=q^n\,\Gamma(1+n/q)/n!$ we have
\[
 \E|P|=c_{n,p}\,|AB_{q,+}^m|,\qquad \E|P^\pm|=c_{n,p}\,|AB_q^m| .
\]
\end{proposition}

We prove both identities at the same time. If $A$ is not surjective, all volumes are zero. So let $A$ be surjective; we may also
omit vectors $a_i=0$. Let $S=\{1\}$ in the first case and $S=\{1,-1\}$ in the second, and let
\[
 d(t)=\max(\{0\}\cup\{st:s\in S\}),
\]
that is, $d(t)=\max(t,0)$ or $d(t)=|t|$. Write $K$ for $AB_{q,+}^m$ or $AB_q^m$, and $P_S$ for $P$ or $P^\pm$, respectively. By
H\"older's inequality and its equality case,
\begin{equation}\label{eq:support}
 h(u)^p:=h_K(u)^p=\sum_{j=1}^md(\ip u{a_j})^p .
\end{equation}
Both volumes will be expressed by the following integrals. Let $I\subset\{1,\dots,m\}$ have $n$ elements, and let $s_i\in S$ for $i\in I$ be such that
the matrix $B$ with columns $b_i=s_ia_i$, $i\in I$, is invertible. We call $B$ a \emph{basis}, and
regard bases with different $I$ or different signs as different. Put
\[
 J_B=|\det B|\int_{(0,\infty)^I}\exp\bigl(-h(B^{-T}r)^p\bigr)\prod_{i\in I}r_i^{p-2}\,dr ,
\]
where $B^{-T}=(B^T)^{-1}$. For $u=B^{-T}r$ we have $\ip u{b_i}=r_i$, so $h(u)^p\ge\sum_{i\in I}r_i^p$. As $p-2>-1$, the integral is finite.

\begin{lemma}\label{lem:K}
$\Gamma(1+n/q)\,|K|=(p-1)^n\sum_BJ_B$.
\end{lemma}

\begin{proof}
Let $F=h^p/p$. Since $t\mapsto d(t)^p$ is continuously differentiable, so is $F$; let $G=\nabla F$. We first show that
\begin{equation}\label{eq:range}
 \inte K\subset G(\{h\le1\})\subset K .
\end{equation}
If $h(u)=0$, then $G(u)=0\in K$ by \eqref{eq:support}. If $h(u)>0$, then $G(u)=h(u)^{p-1}\nabla h(u)$, and $\nabla h(u)\in K$ since the gradient of a support
function is a support point. As $0\in K$, this gives the second inclusion. Now let $x\in\inte K$ and choose $\delta>0$ such that
the ball with centre $x$ and radius $\delta$ lies in $K$. Then $\ip ux\le h(u)-\delta\norm u_2$, and so
\[
 F(u)-\ip ux\ge\tfrac1ph(u)^p-h(u)+\delta\norm u_2\ge\delta\norm u_2-\tfrac1q .
\]
Hence $F-\ip\cdot x$ attains its minimum at some $u$, and $G(u)=x$. By homogeneity
$h(u)^p=\ip u{G(u)}=\ip ux\le h(u)$, so $h(u)\le1$. This proves \eqref{eq:range}.

The hyperplanes $\{u:\ip u{a_j}=0\}$ divide $\R^n$ into finitely many open cones. In such a cone $\Omega$, each term $d(\ip u{a_j})$ is either zero throughout
or equals $\ip ub>0$ for exactly one $b\in\{sa_j:s\in S\}$. We call these vectors $b$ \emph{active} in $\Omega$. On $\Omega$ the function $F$ is
smooth and
\begin{equation}\label{eq:hessian}
 D^2F(u)=(p-1)\sum_{b\text{ active}}\ip ub^{p-2}\,bb^T .
\end{equation}
If the active vectors do not span $\R^n$, then $\det D^2F=0$ on $\Omega$ and $G(\Omega)$ lies in a proper subspace. If they do, $D^2F$ is positive definite on
$\Omega$. In this case $G(u)=G(v)$ with $u\in\Omega$ and $v\in\R^n$ implies $u=v$. Indeed, with $\varphi=(d^p/p)'$,
\[
 0=\ip{G(u)-G(v)}{u-v}=\sum_j\bigl(\varphi(\ip u{a_j})-\varphi(\ip v{a_j})\bigr)\bigl(\ip u{a_j}-\ip v{a_j}\bigr),
\]
where all terms are nonnegative because $\varphi$ is nondecreasing. Moreover $\varphi(s)=\varphi(t)$ with $d(s)>0$ implies $s=t$. So $\ip u{a_j}=\ip v{a_j}$ whenever $a_j$ or
$-a_j$ is active, and $u=v$. Finally, the union of the hyperplanes is a finite union of relatively open cones of dimension less than $n$. On each of
them $G$ is the restriction of a smooth map, since a term either vanishes identically or has constant sign. So the image of the union has measure zero.

We can therefore apply the change of variables formula in each cone whose active vectors span $\R^n$, and add. By \eqref{eq:range},
\[
 \int_{\{h\le1\}}\det D^2F(u)\,du=|K| .
\]
The integrand is defined outside the hyperplanes and homogeneous of degree $n(p-2)$. So the integral over $\{h\le r\}$ is
$r^{n(p-1)}|K|$. Writing $e^{-h^p}=\int_{h^p}^\infty e^{-t}\,dt$ and using $(p-1)/p=1/q$, we get
\begin{equation}\label{eq:gammaint}
 \int_{\R^n}e^{-h(u)^p}\det D^2F(u)\,du=\int_0^\infty e^{-t}\,t^{n/q}\,|K|\,dt=\Gamma(1+n/q)\,|K| .
\end{equation}
On the other hand, \eqref{eq:hessian} and the Cauchy--Binet formula give
\[
 \det D^2F(u)=(p-1)^n\sum_{B:\;B^Tu\in(0,\infty)^I}|\det B|^2\prod_{i\in I}\ip u{b_i}^{p-2}
\]
outside the hyperplanes. We insert this in \eqref{eq:gammaint} and substitute $r=B^Tu$, $du=|\det B|^{-1}dr$, in the term of $B$. The result is the assertion.
\end{proof}

\begin{lemma}\label{lem:P}
$\displaystyle\E|P_S|=\frac{p^n}{n!}\sum_BJ_B$.
\end{lemma}

\begin{proof}
Almost surely $P_S$ has interior points. Up to a set of measure zero it is the union of the non-overlapping cones $\conv(\{0\}\cup f)$ over its facets $f$ with
$0\notin f$. Let $f$ be such a facet. Since $0\in P_S$, there is a unique $u$ with $P_S\subset\{x:\ip ux\le1\}$ and
$f=P_S\cap\{x:\ip ux=1\}$. The facet $f$ is the convex hull of points $sa_i/R_i$ with $s\in S$, and it contains $n$ of them that are affinely independent. As $f$ lies in
a hyperplane that does not contain the origin, these are linearly independent, and the indices $i$ are distinct. So they belong to a
basis $B$ as above.

Conversely, fix a basis $B$ and the values $R_i=r_i$ for $i\in I$. The hyperplane through the points $b_i/r_i$ is $\{x:\ip ux=1\}$ with $u=B^{-T}r$. If $S=\{1,-1\}$, the
points $-b_i/r_i$ lie on $\{x:\ip ux=-1\}$. Thus the points $b_i/r_i$ lie on a facet with outer normal $u$ if and only if
\[
 R_j\ge d(\ip u{a_j})\qquad\text{for all }j\notin I .
\]
For $j\notin I$ the variable $R_j$ has a continuous distribution and is independent of $u$, so almost surely $R_j\ne d(\ip u{a_j})$. As there are finitely many bases, almost surely
every facet not containing the origin is a simplex and comes from exactly one basis. The conditional probability that $B$ gives a
facet is $\exp(-\sum_{j\notin I}d(\ip u{a_j})^p)$, and the corresponding simplex $\conv(0,b_i/r_i:i\in I)$ has volume $|\det B|/(n!\prod_{i\in I}r_i)$.
We multiply by the density $\prod_{i\in I}pr_i^{p-1}e^{-r_i^p}$ and integrate. Since $d(\ip u{a_i})=r_i$ for $i\in I$, the exponentials combine to $e^{-h(u)^p}$, and
the contribution of $B$ to $\E|P_S|$ is $p^nJ_B/n!$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:identity}]
Combine the two lemmas and use $p/(p-1)=q$.
\end{proof}

\section{The inequalities}\label{sec:ineq}

For a compact convex set $C\subset\R^n$ with $0\in C$ let
\[
 D(C)=2^n|C|-|\conv(C\cup(-C))| .
\]
By \eqref{eq:RS}, $D(C)\ge0$; if $C$ has no interior points, it lies in a hyperplane through the origin and $D(C)=0$.
Moreover $D$ is continuous with respect to the Hausdorff metric. Proposition~\ref{prop:identity} gives, for $1<p<\infty$,
\begin{equation}\label{eq:deficit}
 2^n|AB_{q,+}^m|-|AB_q^m|=c_{n,p}^{-1}\,\E D(P)\ge0 .
\end{equation}
Taking $A=P_E$ and identifying $E$ with $\R^n$, we obtain \eqref{eq:main2} for $1<q<\infty$.

A segment containing the origin has the form $[-\alpha v,\beta v]$ with $\alpha,\beta\ge0$, and it equals $[0,-\alpha v]\oplus_p[0,\beta v]$, because the support functions
of the last two segments are never positive at the same point. So every asymmetric $L_p$-zonotope is a Firey sum of segments $[0,a_i]$, $1\le i\le m$. By
\eqref{eq:support}, with $A$ as before,
\[
 Z=AB_{q,+}^m,\qquad Z\oplus_p(-Z)=AB_q^m .
\]
Thus \eqref{eq:deficit} is \eqref{eq:main1} for zonotopes. Since Firey sums and volumes are continuous, \eqref{eq:main1} holds for all asymmetric
$L_p$-zonoids with $1<p<\infty$.

\section{Equality for zonoids}\label{sec:limit}

Let $1<p<\infty$, and let $Z$ be an asymmetric $L_p$-zonoid. If $Z$ is contained in a hyperplane, this hyperplane contains the origin, and both sides of
\eqref{eq:main1} are zero. If $Z=TB_{q,+}^n$, then $Z\oplus_p(-Z)=TB_q^n$, and equality holds because the $2^n$ parts of $B_q^n$ in the orthants have the same
volume. Now suppose that $Z$ has interior points.

Let $Z_k$ be asymmetric $L_p$-zonotopes with $Z_k\to Z$. Write the nonzero generating vectors of $Z_k$ as $w_{ki}^{1/p}\theta_{ki}$ with $w_{ki}>0$ and $\theta_{ki}\in\Sph$, and let
$\mu_k=\sum_iw_{ki}\delta_{\theta_{ki}}$. Then
\begin{equation}\label{eq:mu}
 h_{Z_k}(u)^p=\int_{\Sph}\max(\ip u\theta,0)^p\,d\mu_k(\theta) .
\end{equation}
Integrating over $u$ with respect to the rotation invariant probability measure on $\Sph$, we see that $\mu_k(\Sph)$ is bounded. Passing to a subsequence, we may assume
that $\mu_k$ converges weakly to a finite measure $\mu$. Then \eqref{eq:mu} holds for $Z$ and $\mu$. The support of $\mu$ spans $\R^n$, since otherwise $h_Z(u)=h_Z(-u)=0$ for some $u\ne0$.

\begin{proposition}\label{prop:strict}
If $\supp\mu$ has more than $n$ points, then $|Z\oplus_p(-Z)|<2^n|Z|$.
\end{proposition}

\begin{proof}
Choose distinct points $\theta_1,\dots,\theta_{n+1}\in\supp\mu$ that span $\R^n$. Let $H$ be the convex hull of the origin and these points. Each $\theta_j$ is a vertex of $H$, being the unique
maximizer of $\ip{\theta_j}\cdot$ on $H$. So $H$ has at least $n+1$ vertices different from the origin and is not a simplex with a vertex at the origin. Hence
$D(H)>0$. By continuity there is $\varepsilon\in(0,1)$ such that $D(C)\ge D(H)/2$ for every compact convex set $C$ containing the origin whose Hausdorff distance from $H$ is at most
$2\varepsilon$, and such that the sets $U_j=\{\theta\in\Sph:\norm{\theta-\theta_j}_2<\varepsilon\}$ are pairwise disjoint. As the sets $U_j$ are open and $\mu(U_j)>0$, there are constants
$0<b\le M$ with $b\le\mu_k(U_j)$ for all $j$ and $\mu_k(\Sph)\le M$, for all large $k$.

Let $P_k$ be the random polytope $P$ of Section~\ref{sec:identity} for the generating vectors of $Z_k$. It is the convex hull of the origin and the points
$\varrho_{ki}\theta_{ki}$ with $\varrho_{ki}=w_{ki}^{1/p}/R_i$. For a Borel set $U\subset\Sph$ let $L_k(U)$ be the maximum of $\varrho_{ki}$ over all $i$ with $\theta_{ki}\in U$, or $0$ if there is no such $i$.
Then
\[
 \PP(L_k(U)\le r)=\prod_{i:\,\theta_{ki}\in U}\PP\bigl(R_i\ge w_{ki}^{1/p}/r\bigr)=\exp(-\mu_k(U)\,r^{-p})\qquad(r>0),
\]
and these maxima are independent for disjoint sets. Consider the event that
\[
 1<L_k(U_j)\le1+\varepsilon\quad(1\le j\le n+1)\qquad\text{and}\qquad L_k\Bigl(\Sph\setminus\bigcup_jU_j\Bigr)\le\varepsilon .
\]
For large $k$ its probability is at least
\[
 \eta=e^{-M\varepsilon^{-p}}\Bigl(\min_{b\le t\le M}\bigl(e^{-t(1+\varepsilon)^{-p}}-e^{-t}\bigr)\Bigr)^{n+1}>0 .
\]
On this event the Hausdorff distance of $P_k$ and $H$ is at most $2\varepsilon$. Indeed, for every $j$ there is a point $\varrho\theta\in P_k$ with $\theta\in U_j$ and $1<\varrho\le1+\varepsilon$, and
$\norm{\varrho\theta-\theta_j}_2\le(\varrho-1)+\norm{\theta-\theta_j}_2\le2\varepsilon$. Conversely, let $\varrho\theta$ be one of the points generating $P_k$. If $\theta\in U_j$, its distance from $[0,\theta_j]\subset H$ is
at most $2\varepsilon$, and otherwise its distance from the origin is at most $\varepsilon$.

So $D(P_k)\ge D(H)/2$ on this event, and $D(P_k)\ge0$ always. By \eqref{eq:deficit},
\[
 2^n|Z|-|Z\oplus_p(-Z)|=\lim_{k\to\infty}c_{n,p}^{-1}\,\E D(P_k)\ge\frac{\eta\,D(H)}{2c_{n,p}}>0 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:zonoid}]
Let $1<p<\infty$. It remains to show that equality for $Z$ with interior points implies $Z=TB_{q,+}^n$. By Proposition~\ref{prop:strict}, $\supp\mu$ consists of $n$ linearly independent points
$\theta_1,\dots,\theta_n$. By \eqref{eq:mu} for $Z$ and \eqref{eq:support}, $Z=TB_{q,+}^n$ with $Te_j=\mu(\{\theta_j\})^{1/p}\theta_j$.

Let $p=1$. For a zonotope $Z=A[0,1]^m$ we have $Z+(-Z)=A[-1,1]^m=2Z-A(1,\dots,1)$, so $|Z+(-Z)|=2^n|Z|$. This passes to limits. For $p=\infty$ the
claim is \eqref{eq:RS} with its equality condition, because $B_{1,+}^n=\conv(0,e_1,\dots,e_n)$.
\end{proof}

\section{Equality for projections}\label{sec:projection}

\begin{proof}[Proof of Theorem~\ref{thm:proj}]
Write $a_i=P_Ee_i$.

\emph{Case $1<q<\infty$.} The inequality was proved in Section~\ref{sec:ineq}. As $P_EB_{q,+}^m$ has interior points in $E$, we can apply Section~\ref{sec:limit} to it. For the constant sequence $Z_k=P_EB_{q,+}^m$, the support of $\mu$ is the set of
directions $a_i/\norm{a_i}_2$ with $a_i\ne0$. So by Proposition~\ref{prop:strict} equality implies that there are $n$ linearly independent unit vectors $u_1,\dots,u_n\in E$
and a partition $U_0,\dots,U_n$ of $\{1,\dots,m\}$ such that $a_i=0$ for $i\in U_0$ and $a_i=c_iu_j$ with $c_i>0$ for $i\in U_j$, $j\ge1$. On $E$,
\[
 \mathrm{id}_E=\sum_{i=1}^ma_ia_i^T=\sum_{j=1}^n\Bigl(\sum_{i\in U_j}c_i^2\Bigr)u_ju_j^T .
\]
Applying this to the vectors of the basis dual to $u_1,\dots,u_n$, we see that $u_1,\dots,u_n$ are orthonormal. Hence $\ip{e_i}{u_j}=\ip{a_i}{u_j}$ equals $c_i$ for $i\in U_j$ and $0$ for
$i\notin U_j$. So the vectors $u_j$ have nonnegative coordinates and disjoint supports $U_j$.

Conversely, let $E$ be spanned by unit vectors $u_1,\dots,u_n$ with nonnegative coordinates and disjoint supports. They are orthonormal, and $P_Ee_i=\ip{e_i}{u_j}u_j$ if $i$ is in the support
of $u_j$, and $P_Ee_i=0$ if $i$ is in no support. By \eqref{eq:support}, $P_EB_{q,+}^m=TB_{q,+}^n$, where $Te_j$ is a positive multiple of $u_j$. So equality holds.

\emph{Case $q=1$.} Here $P_EB_{1,+}^m=\conv(0,a_1,\dots,a_m)$ and $P_EB_1^m=\conv(\pm a_1,\dots,\pm a_m)$ is the convex hull of the union of this set and its reflection. The claim
is \eqref{eq:RS} with its equality condition.

\emph{Case $q=\infty$.} We have $P_EB_\infty^m=2P_E[0,1]^m-P_E(1,\dots,1)$.
\end{proof}

\begin{example}\label{ex:q1}
Let $m=3$, $n=2$, and let $E$ be the orthogonal complement of $(1,1,-3)$. The linear map $A:\R^3\to\R^2$ with $Ae_1=e_1$, $Ae_2=e_2$ and $Ae_3=\frac13(e_1+e_2)$ has kernel spanned by
$(1,1,-3)$, so $A=A|_E\,P_E$ with $A|_E$ invertible. Therefore ratios of areas do not change if $P_E$ is replaced by $A$. The set $AB_{1,+}^3$ is the triangle with vertices $0,e_1,e_2$, which contains $Ae_3$, and
$AB_1^3$ is the square with vertices $\pm e_1,\pm e_2$. The areas are $\frac12$ and $2$, so equality holds in \eqref{eq:main2} for $q=1$. But the vectors
$P_Ee_1,P_Ee_2,P_Ee_3$ are nonzero and lie on three different lines, so $E$ is not spanned by two vectors with disjoint supports.
\end{example}

\section{Literature and production}\label{sec:production}

The numbering of \cite{FMMN} refers to the first arXiv version, which was the only one on 3 January 2027. Of \cite{RS58,Weberndorfer,GJ,KMTT,Kitamura,Omega} we consulted only
abstracts, descriptions, or accounts in other papers; the inequality \eqref{eq:RS} and its equality condition are quoted from \cite{FMMN}. Of \cite{Gardner} we read the introduction and the section on the
Rogers--Shephard inequality. A limited search in December 2026, repeated in part on 3 January 2027 (arXiv, Zenodo, GitHub, Hexagon, the
Palomar registry, and the papers listed by Semantic Scholar as citing \cite{FMMN}) found no earlier proof of Theorem~\ref{thm:zonoid} or Theorem~\ref{thm:proj} for general $p$. The thesis of Manui \cite{Manui}, dated August 2026, states
both inequalities as conjectures. No claim of priority is made.

The mathematical argument and an informal note were generated with the AI system Astra~6.3 at the request of the author. Claude Opus~5.6 (Anthropic) checked the argument, added
Corollary~\ref{cor:intrinsic}, and wrote this paper from that material. It also compared Proposition~\ref{prop:identity} with simulations for four choices of $(n,m,p)$ with $n\in\{2,3\}$ and $p\ge3$ and for four planar examples with $1<p<2$, and
evaluated both sides of \eqref{eq:main2} numerically for $1000$ random planar examples; no discrepancy was found. 

Claude Opus~5.6 also wrote a Lean~4 formalization, based on Mathlib and without further axioms. It is available at
\url{https://github.com/YK-math/lp-zonoid-rogers-shephard} (commit \texttt{b4574029a92b}) and is registered in the Palomar registry as
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2027-01-01-000187&version=1}{PALOMAR-2027-01-01-000187}. It contains inequality \eqref{eq:main1}, with the equality cases for $1\le p<\infty$, and
inequality \eqref{eq:main2}, with the equality cases for $1<q\le\infty$. Containment in a hyperplane is expressed there as volume zero, and the equality cases for limits are proved by a
different argument, which uses ultrafilters instead of the weak convergence of measures. The following parts are not formalized: the equality condition in \eqref{eq:RS} and its consequences, that is,
the equality cases for $p=\infty$ and part~(b) of Theorem~\ref{thm:proj}; Corollary~\ref{cor:intrinsic}; and Example~\ref{ex:q1}. No human expert has checked the work, and it has not
been peer reviewed.

\end{document}